\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\F}{\mathcal F}
\newcommand{\G}{\mathcal G}
\newcommand{\T}{\mathcal T}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\loss}{\lambda}
\newcommand{\pmax}{p_*}

\title{A finite entropy bound for union-closed families\\
       of bounded maximal-column trace height}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $\F$ be a union-closed family of $m\ge 1$ distinct nonempty
finite sets. Select one representative of each distinct inclusion-maximal
column of its incidence matrix. Suppose that every strictly increasing
chain of traces on these representatives has at most $h$ terms.
We prove that if no element occurs in more than half of the sets, then
\[
  \log_2 m \le (2^h-1)
  \left(\frac54+\frac{h-1}{2}\log_2 e\right).
\]
In particular, at trace height at most five, $m\ge 2^{129}$ guarantees
a strict majority. For fixed $h$ the maximum relative frequency is
asymptotically at least $2^{h-1}/(2^h-1)$. The proof retains the entropy
of the rows within each trace and uses a one-parameter variation of
the row distribution to induct on trace height.
\end{abstract}

\section{Introduction}

Frankl's union-closed sets conjecture asks whether every finite
union-closed family with nonempty ground set has an element belonging
to at least half of its members \cite[Section~1]{BruhnSchaudt}.
Equivalently, if the empty set is excluded, one asks for a
\emph{strict} majority. Indeed, adjoining the empty set increases the
size of the family by one without changing any element count.
Conversely, deleting the empty set preserves union closure, and a
strict majority in the resulting family gives at least half in the
original family by integrality.

Throughout, $\F$ is a finite nonempty family of distinct nonempty
finite sets, closed under pairwise union. We call its members
\emph{rows}. Write
\[
 U=\bigcup\F,\qquad m=|\F|,\qquad
 B_x=\{A\in\F:x\in A\}\quad(x\in U).
\]
For each distinct inclusion-maximal member of $\{B_x:x\in U\}$,
choose one point giving that column. Call these points \emph{markers}
and denote their set by $M$. Since each column is contained in a
maximal column, the maximum relative frequency satisfies
\[
 \pmax=\max_{x\in U}\frac{|B_x|}{m}
      =\max_{i\in M}\frac{|B_i|}{m}.
\]
For $\G\subseteq\F$ put
$\T(\G)=\{A\cap M:A\in\G\}$. The \emph{trace height} of $\G$ is
the largest number of terms in a strictly increasing inclusion chain
in $\T(\G)$. Changing representatives only relabels the traces.
We always use the markers of $\F$, including when we pass to a
subfamily $\G$.

All logarithms are to base two, except that $\ln$ denotes the natural
logarithm. Put
\[
 L=\log m,\qquad d_k=\frac{1}{2^k-1},\qquad
 \loss_k=\frac{k-1}{2}\log e\qquad(k\ge 1).
\]

\begin{theorem}\label{thm:main}
Let $h\ge 1$ be an integer bounding the trace height of $\F$. Then
\begin{equation}\label{eq:main}
  2(1-\pmax)(L-\loss_h)\le (1-d_h)L+\frac54.
\end{equation}
In particular, if $\pmax\le 1/2$, then
\begin{equation}\label{eq:size}
  \log m\le (2^h-1)\left(\frac54+\frac{h-1}{2}\log e\right).
\end{equation}
If the trace height is at most five and $m\ge 2^{129}$, then
$\pmax>1/2$.
\end{theorem}

For any sequence of such families with $m\to\infty$ and a common
trace height bound $h$, division of \eqref{eq:main} by $L$ gives
\[
  \liminf_{m\to\infty}\pmax\ge \frac{1+d_h}{2}
    =\frac{2^{h-1}}{2^h-1}.
\]
There is no bound on the number of rows with a given trace or on
the length of a chain of such rows.

\paragraph{Ordinary height and trace multiplicity.}
The ordinary height counts the terms in a longest chain of rows.
Tian \cite[Theorem~1.1]{Tian} proves a strict majority at ordinary
height at most four, for every family size. Trace height is at most
ordinary height, since a chain of traces lifts to a chain of rows by
taking successive unions of representatives. The difference can be
arbitrarily large. For example, take distinct points $a,b,c_1,\ldots,c_n$
and form the union-closed family
\[
 \bigl\{\{a\},\{b\}\bigr\}
 \ \cup\
 \bigl\{\{a,b\}\cup\{c_1,\ldots,c_j\}:0\le j\le n\bigr\},
\]
where the list of $c$'s is empty for $j=0$. The markers are $a,b$,
the ordinary height is $n+2$, and the trace height is two. Each
marker occurs in two of the three distinct traces but in $n+2$ of
the $n+3$ rows. Thus even for the columns that determine $\pmax$,
counting distinct traces can change the relative frequencies.

\paragraph{Entropy and conditioning.}
Gilmer \cite{Gilmer} obtained a constant lower bound for $\pmax$ by
studying the entropy of the union of two independent random rows.
Jahangiri \cite[Corollary~10]{Jahangiri} varies the mass on the two
sides of a pivot element to obtain a finite lower bound tending to
$(3-\sqrt5)/2$ without a height hypothesis.

In Section~\ref{sec:entropy} we group the columns into blocks, each
dominated by a maximal column. If one input row misses the marker
of a block, the union reveals the entire corresponding
block of the other row. At the markers themselves, a binary entropy
inequality lets us count part of the entropy from both inputs.
The total entropy left uncounted in a single row is at most $\loss_h$,
because each uncertain marker omission strictly decreases the union
of the traces compatible with the observed bits.

In Section~\ref{sec:conditioning} we maximize the resulting lower bound
for union entropy over all row distributions. At a maximizer, varying the mass
on rows missing one marker gives a bound in terms of two unions.
One has both inputs missing the marker, so induction applies. The
other has exactly one such input, so its support lies on the opposite
side of the partition. Keeping both support sizes in the estimate
gives the recurrence $d_k=d_{k-1}/(2+d_{k-1})$.

\section{Entropy in the blocks of a row}\label{sec:entropy}

Assign each point $x\in U$ to a marker $i$ with $B_x\subseteq B_i$,
assigning each marker to itself. Denote the resulting blocks by
$V_i$, $i\in M$. The key property is
\begin{equation}\label{eq:block}
  i\notin A\quad\Longrightarrow\quad A\cap V_i=\varnothing
  \qquad(A\in\F).
\end{equation}
In particular, every row contains a marker. Order the points block
by block, with the marker first in each block. This order and the
blocks remain fixed throughout the proof.

For $0\le q\le 1$ set
\[
 a(q)=-q\log q,\qquad c(q)=a(1-q),\qquad b(q)=a(q)+c(q),
\]
with $a(0)=0$. Write $H(P)=\sum_z a(P(z))$ for the entropy of a
finite law $P$ and $H(X)$ for the entropy of the law of $X$.
Conditional entropy is the average of the entropies of the
conditional laws. Factoring joint probabilities gives the chain
rule. Concavity of $a$ implies concavity of $H$, so averaging over
permutations of the support gives $H(P)\le\log|\supp P|$. Averaging
the conditional laws of a finer partition also shows that further
conditioning cannot increase conditional entropy.

Let $X$ be a random row of law $P$. Write $X_x=\ind_{\{x\in X\}}$
and let $X_{<x}$ denote the prefix of bits preceding $x$. Define
\[
 q_x=\Pr_P(X_x=0\mid X_{<x}),\qquad
 r_i(P)=\Pr_P(i\notin X)=\E_P q_i\quad(i\in M).
\]
Here $q_x$ is a random variable, defined arbitrarily on prefixes
of probability zero. Put $f=a+c/2$ and set
\begin{align}
 E_i(P)&=\E_P f(q_i)
       +\sum_{x\in V_i\setminus\{i\}}\E_P b(q_x),
       \label{eq:retained}\\
 J(P)&=\frac12\sum_{i\in M}\E_P c(q_i).
       \label{eq:remainder}
\end{align}
The chain rule gives the decomposition
\begin{equation}\label{eq:decomp}
 H(P)=\sum_{i\in M}E_i(P)+J(P).
\end{equation}
Thus the only contributions set aside in $J$ come from markers.

\begin{lemma}\label{lem:concave}
The functions $E_i$ and $J$ are nonnegative, continuous and concave
on the simplex of row laws. Along any segment of laws they are
differentiable in the relative interior of the segment.
\end{lemma}

\begin{proof}
For a fixed prefix let $u$ be its probability and $v$ the probability
of that prefix followed by a zero. Its contribution to an expectation
in \eqref{eq:retained} or \eqref{eq:remainder} has the form
$u g(v/u)$ for $g=f,b$ or $c$, up to a constant factor. Both $u$
and $v$ are linear in the law. In a mixture with weights $\theta_j$
and corresponding masses $u_j,v_j$, we have, for $u>0$,
\[
 \frac vu=\sum_{j:\,u_j>0}\frac{\theta_j u_j}{u}\frac{v_j}{u_j}.
\]
The weights sum to one. Concavity of $g$ gives concavity of the
contribution after multiplication by $u$.
At $u=0$ the contribution extends continuously by zero since $g$
is bounded. On the open segment the support is fixed, so at any
prefix of positive mass the ratio is either identically zero,
identically one, or smooth with values in $(0,1)$. This also proves
differentiability.
\end{proof}

\begin{lemma}\label{lem:height}
If $\G\subseteq\F$ is nonempty and union-closed with trace height
at most $k$, then every law $P$ on $\G$ satisfies $J(P)\le\loss_k$.
\end{lemma}

\begin{proof}
For a prefix $u$ of positive probability consider the trace
\[
 T(u)=\bigcup_{\substack{A\in\supp P\\ A\text{ has prefix }u}}
                (A\cap M).
\]
The union of the corresponding rows belongs to $\G$ by union
closure. Consequently $T(u)\in\T(\G)$, even if that union has zero
probability under $P$.

Along the successive prefixes of a sampled row the traces $T(u)$
decrease under inclusion. Suppose the next point is a marker $i$
with $0<q_i<1$. Some compatible row contains $i$, so $i\in T(u)$.
If the sampled bit is zero, the next trace loses $i$. There are at
most $k-1$ strict decreases along each path. Taking expectations,
conditioning just before each marker, gives
\[
 \sum_{i\in M}\E_P\!\left[q_i\ind_{\{0<q_i<1\}}\right]
 =\E_P\sum_{i\in M}\ind_{\{X_i=0,\ 0<q_i<1\}}\le k-1.
\]
For $0<q<1$, the inequality $-\ln(1-q)\le q/(1-q)$ gives
$c(q)\le q\log e$. Since $c(0)=c(1)=0$, \eqref{eq:remainder}
now gives $J(P)\le (k-1)(\log e)/2$.
\end{proof}

\section{The union of two independent rows}

For two row laws $P,Q$ define the symmetric function
\begin{equation}\label{eq:R}
 R(P,Q)=\sum_{i\in M}\bigl(E_i(P)r_i(Q)+E_i(Q)r_i(P)\bigr).
\end{equation}

\begin{lemma}\label{lem:union}
Let $X,Y$ be independent rows with respective laws $P,Q$. Then
\[
 R(P,Q)\le H(X\cup Y).
\]
In particular, if both laws are supported on a union-closed
subfamily $\G$, then $R(P,Q)\le\log|\G|$.
\end{lemma}

\begin{proof}
Put $Z=X\cup Y$. Since $Z_{<x}$ is determined by $X_{<x},Y_{<x}$,
the chain rule gives
\[
 H(Z)\ge\sum_{x\in U}H(Z_x\mid X_{<x},Y_{<x}).
\]
Fix a pair of input prefixes of positive probability. The two
conditional input bits are independent. Denote their respective
probabilities of absence by $q$ and $s$.

At a marker $i$ the union bit has entropy $b(qs)$. We have
\[
 a(qs)=s a(q)+q a(s),\qquad
 c(qs)\ge\max\{s c(q),q c(s)\},
\]
where the second inequality follows from concavity and $c(0)=0$.
Taking the mean of the two lower bounds for $c(qs)$ yields
\[
 b(qs)\ge s f(q)+q f(s).
\]
Upon averaging, $s$ and $f(q)$ are independent and $\E s=r_i(Q)$.
The other term factors in the same way.

At $x\in V_i\setminus\{i\}$ both marker bits are already known.
The conditional entropy of $Z_x$ at these prefixes is at least
\[
 \ind_{\{Y_i=0\}}b(q)+\ind_{\{X_i=0\}}b(s).
\]
Indeed, if exactly one marker bit is zero, \eqref{eq:block} makes
the union bit equal to the other input bit. If both are zero, both
input bits are deterministic. If both are one, the displayed lower
bound vanishes. Independence again factors the expectations.
Summing over the blocks gives \eqref{eq:R} as a lower bound for
$H(Z)$. For the last assertion, $Z$ takes values in $\G$.
\end{proof}

\section{Conditioning at a maximizing law}\label{sec:conditioning}

For a law $P$ call a marker \emph{active} if it belongs to a row
of positive $P$-probability. At least one marker is active, since
every row contains a marker. If $i$ is inactive, \eqref{eq:block}
implies $E_i(Q)=0$ for every law $Q$ supported on $\supp P$.

\begin{lemma}\label{lem:variation}
Let $P$ maximize $R(P,P)$ over the laws on a nonempty subfamily
$\G\subseteq\F$. Let $r$ be the largest $r_i(P)$ over active
markers, and suppose $r>0$. Choose an active marker $j$ attaining
$r$, and write $A$ and $B$ for the conditional laws given $j$
absent and $j$ present, respectively. Then
\begin{align}
 R(P,P)&\le R(A,P)+r\log(1/r), \label{eq:tangent}\\
 R(A,P)&\le rR(A,A)+(1-r)R(A,B)+b(r). \label{eq:chord}
\end{align}
\end{lemma}

\begin{proof}
Activity gives $r<1$. Set $P_t=tA+(1-t)B$ for $0\le t\le 1$.
Then $P_r=P$ and disjointness of the supports gives
\begin{equation}\label{eq:mixentropy}
 H(P_t)=b(t)+tH(A)+(1-t)H(B).
\end{equation}
For a fixed law $Q$ and $w\ge 0$, put
$\Phi_{Q,w}(t)=wH(P_t)-R(P_t,Q)$. Expanding by
\eqref{eq:decomp} and \eqref{eq:R} yields
\begin{align*}
 \Phi_{Q,w}(t)
 &=wJ(P_t)+\sum_{i\in M}\bigl(w-r_i(Q)\bigr)E_i(P_t)\\
 &\hspace{2em}-\sum_{i\in M} E_i(Q)r_i(P_t).
\end{align*}
The last sum is affine in $t$, and $E_i(P_t)$ vanishes identically
for every marker inactive under $P$. By Lemma~\ref{lem:concave},
$\Phi_{Q,w}$ is concave whenever $w\ge r_i(Q)$ for every marker
active under $P$.

First take $Q=P$ and $w=r$. The function $(t,u)\mapsto R(P_t,P_u)$
is differentiable on the open square by Lemma~\ref{lem:concave}
and \eqref{eq:R}. By maximality on the diagonal and symmetry,
\[
 0=\left.\frac{d}{dt}R(P_t,P_t)\right|_{t=r}
   =2\left.\frac{d}{dt}R(P_t,P)\right|_{t=r}.
\]
The tangent bound
$\Phi_{P,r}(1)\le\Phi_{P,r}(r)+(1-r)\Phi_{P,r}'(r)$
therefore gives
\begin{align*}
 R(P,P)-R(A,P)
 &\le r\left(H(P)-H(A)
       +(1-r)\left.\frac{d}{dt}H(P_t)\right|_{t=r}\right)\\
 &=r\bigl(b(r)+(1-r)b'(r)\bigr)=r\log(1/r),
\end{align*}
using \eqref{eq:mixentropy} and $b'(r)=\log((1-r)/r)$.
This proves \eqref{eq:tangent}.

Now take $Q=A$ and $w=1$. The chord bound
\[
 \Phi_{A,1}(r)\ge r\Phi_{A,1}(1)+(1-r)\Phi_{A,1}(0)
\]
gives \eqref{eq:chord} by \eqref{eq:mixentropy} and symmetry.
\end{proof}

\begin{proposition}\label{prop:induction}
Let $\G\subseteq\F$ be a nonempty union-closed subfamily of trace
height at most $k$, and put $N=\log|\G|$. Every law $P$ on $\G$
satisfies
\begin{equation}\label{eq:induction}
 R(P,P)\le (1-d_k)N+C_k,
\end{equation}
where $C_1=0$, $C_2=28/27$ and $C_k=5/4$ for $k\ge 3$.
\end{proposition}

\begin{proof}
We induct on $k$. The trace of $\bigcup\G$ is a greatest element
of $\T(\G)$. At height one it is the only trace. Each marker is
therefore either always present, giving $r_i(P)=0$, or always
absent, giving $E_i(P)=0$. Thus $R(P,P)=0$, as required since
$d_1=1$. When $N=0$ the conclusion also follows directly from
Lemma~\ref{lem:union}.

Suppose $k\ge 2$ and $N>0$. By continuity on the compact simplex
there is a law $P$ maximizing $R(P,P)$. Write
\[
 D=N-R(P,P),\qquad d=d_{k-1},\qquad C=C_{k-1}.
\]
Lemma~\ref{lem:union} gives $D\ge 0$. With $r$ as in
Lemma~\ref{lem:variation}, inactive blocks contribute zero, so
\begin{equation}\label{eq:rbound}
 N-D=2\sum_{i\in M}r_i(P)E_i(P)
     \le 2rH(P)\le 2rN.
\end{equation}
If $r=0$, this proves the claim. Assume $r>0$ and use the marker
$j$ and the laws $A,B$ of Lemma~\ref{lem:variation}.

\medskip
\noindent\emph{The two support sizes.}
Partition $\G$ into $\G_0$ and $\G_1$ according as $j$ is absent
or present. Write $s=|\G_0|/|\G|$. Both parts are nonempty,
and $s$ need not equal $r$, the mass assigned to $\G_0$ by $P$.
The family $\G_0$ is union-closed. Every chain in $\T(\G_0)$
extends strictly by appending the greatest trace of $\G$, which
contains $j$. Thus $\G_0$ has trace height at most $k-1$.
Induction on $\G_0$ and Lemma~\ref{lem:union} for a mixed pair give
\begin{align*}
 R(A,A)&\le (1-d)(N+\log s)+C,\\
 R(A,B)&\le N+\log(1-s),
\end{align*}
since the union of a row from each part belongs to $\G_1$.
The functional $R$ here uses the same blocks and order on both
$\G_0$ and $\G$.

Combining these estimates with \eqref{eq:tangent} and
\eqref{eq:chord} yields
\begin{align*}
 R(P,P)
 &\le N-r(dN-C)+r\log(1/r)+b(r)\\
 &\qquad{}+r(1-d)\log s+(1-r)\log(1-s).
\end{align*}
The expression $r\log s+(1-r)\log(1-s)$ is maximized at $s=r$.
Since $\log(1-s)\le 0$ and $0<d\le 1$, it follows that
\begin{align*}
 &r(1-d)\log s+(1-r)\log(1-s)\\
 &\qquad\le (1-d)\bigl(r\log s+(1-r)\log(1-s)\bigr)\\
 &\qquad\le -(1-d)b(r).
\end{align*}
Consequently
\begin{equation}\label{eq:deficit}
 D\ge r(dN-C)-r\log(1/r)-d b(r).
\end{equation}

\medskip
\noindent\emph{Closing the induction.}
We use $b(r)\le 1$ and
\[
 r\log(1/r)\le\frac{1}{e\ln 2}<\frac59.
\]
The maximum occurs at $r=1/e$. For the numerical inequality, the
series for $e$ through degree four gives $e>27/10$, and
\begin{equation}\label{eq:ln}
 \ln 2=2\int_0^{1/3}\frac{dz}{1-z^2}
       >2\int_0^{1/3}(1+z^2)\,dz=\frac{56}{81}.
\end{equation}

We have $d_k=d/(2+d)$. If $dN\le C$, then
$d_kN\le C/(2+d)\le C_k$, so $D\ge 0$ suffices.
If $dN>C$, substitute $r\ge (1-D/N)/2$ from \eqref{eq:rbound}
into \eqref{eq:deficit} to obtain
\begin{align*}
 \left(1+\frac d2\right)D
 &\ge \frac{dN}{2}-\frac C2+\frac{DC}{2N}-\frac59-d\\
 &\ge \frac{dN}{2}-\frac C2-\frac59-d.
\end{align*}
Thus $D\ge d_kN-C_k$ follows provided that
\[
 \frac{C/2+5/9+d}{1+d/2}\le C_k.
\]
The left side equals $28/27$ for $k=2$ and $76/63$ for $k=3$.
For $k\ge 4$ we have $C=C_k=5/4$, and the required inequality
reduces to $3d/8\le 5/72$, which holds for $d\le 1/7$.
This proves \eqref{eq:induction} at the maximum and hence for
every law on $\G$.
\end{proof}

\section{The maximum frequency}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $P$ be uniform on $\F$. Then $H(P)=L$ and
$r_i(P)\ge 1-\pmax$ for each marker $i$. By \eqref{eq:decomp}
and Lemma~\ref{lem:height},
\begin{align*}
 R(P,P)&=2\sum_{i\in M}r_i(P)E_i(P)\\
       &\ge 2(1-\pmax)\bigl(L-J(P)\bigr)\\
       &\ge 2(1-\pmax)(L-\loss_h).
\end{align*}
Proposition~\ref{prop:induction} with $\G=\F$ gives
\eqref{eq:main} since $C_h\le 5/4$.

If $\pmax\le 1/2$, the nonnegativity of
$L-J(P)=\sum_i E_i(P)$ gives $R(P,P)\ge L-J(P)$ directly.
Hence $d_h L\le 5/4+J(P)\le 5/4+\loss_h$, proving
\eqref{eq:size}. For $h=5$, \eqref{eq:ln} gives
\[
 31\left(\frac54+\frac{2}{\ln 2}\right)
 <31\left(\frac54+\frac{162}{56}\right)
 =\frac{899}{7}<129.
\]
Thus $m\ge 2^{129}$ rules out $\pmax\le 1/2$ at trace height
at most five.
\end{proof}

\section{Discussion}

For each fixed $h$, \eqref{eq:size} bounds the number of rows
in a possible counterexample. It also leaves only finitely many
incidence matrices to consider after equal columns are identified.
Indeed, an $m$-row matrix has at most $2^m-1$ distinct nonzero
columns. Deleting duplicate columns preserves the distinctness of
rows, union closure, trace height and the maximum relative frequency.

The size bound grows rapidly with $h$. In particular, at trace
height five it leaves open the strict-majority question below the
stated threshold in cases beyond the available ordinary-height
results. A quantitative question is whether the factor $2^h-1$
in \eqref{eq:size} can be reduced by exploiting the distribution
of the rows within the traces. The unrestricted union-closed sets
conjecture remains unresolved by this argument.

\bibliographystyle{plain}
\bibliography{refs}

@article{BruhnSchaudt,
  author  = {Bruhn, Henning and Schaudt, Oliver},
  title   = {The journey of the union-closed sets conjecture},
  journal = {Graphs and Combinatorics},
  volume  = {31},
  year    = {2015},
  pages   = {2043--2074},
  doi     = {10.1007/s00373-014-1515-0}
}

@misc{Gilmer,
  author = {Gilmer, Justin},
  title  = {A constant lower bound for the union-closed sets conjecture},
  year   = {2022},
  note   = {\href{https://arxiv.org/abs/2211.09055v2}{arXiv:2211.09055v2}}
}

@misc{Jahangiri,
  author = {Jahangiri, Sepehr},
  title  = {A tilted entropy lemma for union-closed families},
  year   = {2026},
  note   = {\href{https://arxiv.org/abs/2612.17059v1}{arXiv:2612.17059v1}}
}

@misc{Tian,
  author = {Tian, Chenxiao},
  title  = {{Frankl}'s union-closed sets conjecture: Height four and
            structural reductions at height five},
  year   = {2026},
  note   = {\href{https://arxiv.org/abs/2608.25147v1}{arXiv:2608.25147v1}}
}

\end{document}